\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\eps}{\varepsilon}

\kiwititle{Simultaneous reduction of a lattice basis and its dual}{Polynomial bounds for simultaneous reduction of a lattice basis and its dual}
\kiwiauthor
\date{January 2, 2027}
\hypersetup{pdfsubject={Geometry of numbers}}

\begin{document}
\begin{abstract}
Seysen proved that every Euclidean lattice of rank \(n\) has a basis
\((b_i)\) whose dual basis \((b_i^*)\) satisfies
\(\max_i\|b_i\|\,\|b_i^*\|\le n^{O(\log n)}\).
Bennett, Dadush and Stephens-Davidowitz asked whether a polynomial
bound is possible. We prove that for every \(\eps>0\) one can choose
the basis so that
\(\max_i\|b_i\|\,\|b_i^*\|\le C_\eps n^{16+\eps}\).
The proof gives polynomial bounds for two quantities. An integral
change of basis controls the entries of an upper unitriangular matrix
and its inverse simultaneously. A geometric argument controls how far
the Gram--Schmidt lengths can decrease along a basis. It uses the
reverse Minkowski theorem and a probabilistic choice of vectors in
a lattice and in the dual of an orthogonal projection.
\end{abstract}
\maketitle

\section{Introduction}

A basis of a Euclidean lattice determines a second basis, in the dual
lattice, by the conditions \(\langle b_i,b_j^*\rangle=\delta_{ij}\).
The dual vector \(b_i^*\) is normal to the span of the other basis
vectors and has length equal to the reciprocal of the distance
from \(b_i\) to that span. Thus
\(\|b_i\|\,\|b_i^*\|\) is the ratio of the length of \(b_i\) to
the length of its perpendicular component.
How small can one make the largest of these ratios, uniformly over
all lattices of a given rank?

Let \(\Lambda\) be a Euclidean lattice of rank \(n\ge1\). We take its
real span as the ambient space. For any basis
\(\Bcal=(b_1,\dots,b_n)\) of \(\Lambda\), we follow Bennett, Dadush and
Stephens-Davidowitz~\cite{BDS} in writing
\[
 S(\Bcal)=\max_{1\le i\le n}\|b_i\|\,\|b_i^*\|,
 \qquad S(\Lambda)=\inf_{\Bcal} S(\Bcal).
\]
Once the basis is chosen, both its dual and the pairing of the vectors
are fixed. Exchanging the two bases leaves \(S(\Bcal)\) unchanged.

H\aa stad and Lagarias~\cite{HL} obtained an upper bound
\(\exp(O(n^{1/3}))\) for \(S(\Lambda)\) in the formulation
of~\cite{Seysen}.
Seysen~\cite{Seysen} improved this to \(n^{O(\log n)}\).
In asking for the correct order of growth, Bennett, Dadush and
Stephens-Davidowitz~\cite[\S\,1.3]{BDS} observed that no family of
lattices was known for which \(S(\Lambda)\) grew faster than every
polynomial in the rank. The following theorem confirms that a
polynomial upper bound holds. All logarithms are natural unless a
base is indicated.

\begin{theorem}\label{thm:main}
For every \(\eps>0\) there is a constant \(C_\eps\) such that every
Euclidean lattice of rank \(n\ge1\) has a basis \(\Bcal\) with
\begin{equation}\label{eq:main}
 S(\Bcal)\le C_\eps n^{16+\eps}.
\end{equation}
More precisely, for each fixed \(0<\beta\le1/10\) there is a choice of
basis with
\begin{equation}\label{eq:beta}
 S(\Bcal)\le C_\beta n^{16+4\beta}
                      \bigl(\log(n+2)\bigr)^{2+2/\beta}.
\end{equation}
\end{theorem}

For example, \(\beta=1/10\) gives the bound
\(O(n^{82/5}\log^{22}(n+2))\). In~\eqref{eq:beta} the constant depends
only on \(\beta\), with no uniformity asserted as \(\beta\) tends to zero.
The choice of basis may also depend on \(\beta\).

\begin{remark}[Normalizations]\label{rem:normalizations}
Seysen's theorem~\cite[Theorem~7]{Seysen} bounds the maximum.
The measure of nonorthogonality reduced by his algorithm and studied
in~\cite{SeysenMeasure} is the sum of squared products.
Maze~\cite[\S\,2]{Maze} gives explicit constants for the
quasipolynomial estimate in the sum convention.
For a given basis the two measures satisfy
\[
 S(\Bcal)^2\le\sum_{i=1}^n\|b_i\|^2\,\|b_i^*\|^2\le n S(\Bcal)^2.
\]
Thus a bound \(S(\Bcal)\le K\) gives the upper bound \(nK^2\)
in the sum convention. We use the maximum throughout.
\end{remark}

\subsection{Two sources of loss}
We use \(\ll\) and \(\gg\) for inequalities up to a positive constant.
The constants \(c,C>0\) may change from line to line. A subscript
\(\beta\) indicates dependence on the fixed parameter \(\beta\).

In orthonormal coordinates a basis matrix has the form
\(O\diag(g_1,\ldots,g_n)U\), where \(O\) is orthogonal, the \(g_i\)
are the Gram--Schmidt lengths and \(U\) is upper unitriangular.
Right multiplication by an integral upper unitriangular matrix \(Z\)
changes \(U\) to \(UZ\) while preserving the \(g_i\). Seysen's
inequality, recalled in Lemma~\ref{lem:assembly}, separates the
problem into controlling the entries of \(UZ\) and its inverse, and
controlling decreases in the list of lengths. Both estimates in the
classical argument are quasipolynomial. We give polynomial estimates
for each.

For \(F=\R\) or \(\Z\) let \(N_n(F)\) denote the upper unitriangular
matrices over \(F\). Following~\cite[\S\,2.6.2]{BDS}, write
\[
 S'(W)=\max_{i,j}\bigl\{|W_{ij}|,|(W^{-1})_{ij}|\bigr\},
 \qquad
 \zeta(n)=\sup_{U\in N_n(\R)}\,\inf_{Z\in N_n(\Z)} S'(UZ).
\]
Seysen's estimate for \(\zeta(n)\) is \(n^{O(\log n)}\)
\cite{Seysen}. See also~\cite[Theorem~19]{BDS} and~\cite[\S\,2]{Maze}.
For a later use of Seysen's unitriangular reduction, see Espitau,
Kirchner and Fouque~\cite[Appendix~A.4]{EKF}.

\begin{theorem}[Unitriangular matrices]\label{prop:shear}
For \(n\ge1\) and \(U\in N_n(\R)\), there exists \(Z\in N_n(\Z)\)
such that \(S'(UZ)\le 2(n+1)^5\). In particular
\(\zeta(n)\le 2(n+1)^5\).
\end{theorem}

For the second estimate, the relevant quantity is
\[
 \eta(\Bcal)=\max_{1\le i\le j\le n}\frac{g_i}{g_j}.
\]
Since \(i\le j\), only decreases in length can give a ratio greater
than one. For Hermite--Korkin--Zolotarev bases over \(\mathbb Q\),
the classical estimate of Lagarias, Lenstra and Schnorr~\cite{LLS}
gives \(\eta(\Bcal)\le n^{O(\log n)}\) in the formulation
of~\cite[Theorem~17]{BDS}. Ajtai~\cite[Theorem~1.9]{Ajtai}
showed that for some Hermite--Korkin--Zolotarev bases
\(g_1/g_n\ge n^{c\log n}\) for an absolute constant \(c>0\).
Dadush, Regev and Stephens-Davidowitz~\cite[\S\,1.2]{DRS} asked
whether every lattice admits some basis for which \(\eta(\Bcal)\)
is polynomially bounded in \(n\). Bennett~\cite[\S\S\,1.5 and~7.2.3]{Bennett}
discusses this question in the notation used here.
See also Li~\cite{Li} for partial results on basis ratios.
The next theorem answers the question affirmatively.

\begin{theorem}[Gram--Schmidt lengths]\label{thm:ratios}
For every \(0<\beta\le1/10\), each Euclidean lattice of rank \(n\ge1\)
has a basis \(\Bcal\) with
\[
 \eta(\Bcal)\ll_\beta n^{5+4\beta}\bigl(\log(n+2)\bigr)^{2+2/\beta}.
\]
\end{theorem}

The exponent in~\eqref{eq:beta} can now be read off from the inequality
\(S(\Bcal Z)\le n S'(UZ)^2\eta(\Bcal)\). The dimension contributes
one power, the squared matrix estimate contributes ten, and the
length ratios contribute \(5+4\beta\). The optimal exponent remains open.

\subsection{Why two projections are useful}
The geometric proof uses the canonical filtration of the lattice.
It suffices to treat its successive factors after scaling each to
covolume one. In these factors the reverse Minkowski theorem of
Regev and Stephens-Davidowitz~\cite{RSD}, originating in a conjecture
of Dadush studied by Dadush and Regev~\cite{DR}, controls a Gaussian sum over the
lattice and the corresponding sum over its dual.

The difficulty is to retain this control as the dimension falls.
Taking a vector \(v\) first in a basis prescribes the first
Gram--Schmidt length \(\|v\|\). It also divides the covolume by
\(\|v\|\) when we pass to the orthogonal projection.
A dual vector \(w\) on that projection lets us prescribe the last
length \(1/\|w\|\) at the same time. Matching the two choices keeps
the intervening lattice's covolume between \(1/2\) and \(2\).
The Gaussian estimates persist at the cost of decreasing the radius
by a factor \(e^{-2/h}\) at rank \(h\). The resulting product of
losses is polynomial.

For each choice we sample a lattice vector with probability
proportional to a Gaussian weight divided by its length. Integrating a
translated Gaussian along the vector counts the projected points
with a multiplicity that detects whether the vector is a proper
integer multiple. A single expectation bound therefore gives both
primitivity and control of the Gaussian sum after projection.
This is an existence argument. We make no assertion about the cost of
finding the basis.

\subsection{Context and organization}
Bennett, Dadush and Stephens-Davidowitz~\cite[\S\,1.3]{BDS}
explain how the quality of simultaneous reduction enters their bound
on lattice distortion. Berg and Henk~\cite[Remark~4.2]{BH} make a
similar observation for a discrete version of John's theorem.
The former use the maximum and the latter the sum in
Remark~\ref{rem:normalizations}. Hunkenschr\"oder, Reuland and
Schymura~\cite{HRS} also use simultaneous reduction in their study
of compact representations of lattice Voronoi cells.

Section~\ref{sec:prelim} recalls Seysen's inequality and the Gaussian
and structural facts we need. Section~\ref{sec:shear} proves
Theorem~\ref{prop:shear} independently. Section~\ref{sec:geometry}
deduces Theorems~\ref{thm:ratios} and~\ref{thm:main} from a projection
lemma. Section~\ref{sec:gaussian} turns that lemma into an integral
estimate. Sections~\ref{sec:outer} and~\ref{sec:central} treat the two
parts of the integral.

References to Bennett, Dadush and Stephens-Davidowitz~\cite{BDS}
use the numbering of the ESA proceedings. For~\cite{BH,DRS,Maze,RSD}
we use the preprint versions listed in the bibliography.

\section{Preliminaries}\label{sec:prelim}

\subsection{Lattices and change of basis}
Write \(\det L\) for the covolume of a lattice \(L\) in its span, and
\[
 L^*=\{y\in\Span L:\langle y,x\rangle\in\Z\text{ for all }x\in L\}.
\]
Then \(\det L^*=1/\det L\). A sublattice \(J\subseteq L\)
is primitive if \(J=L\cap\Span J\). For such a sublattice, the
quotient \(L/J\) is identified with the orthogonal projection of
\(L\) onto the orthogonal complement of \(\Span J\) in \(\Span L\).
For \(0\ne v\in L\), let \(\pi_v\) denote orthogonal projection
onto \(v^\perp\) within \(\Span L\). We call \(v\) primitive if
\(L\cap\R v=\Z v\). The dual of the projected lattice is
\((\pi_v L)^*=L^*\cap v^\perp\), since a functional orthogonal to
\(v\) has identical values on a point and its projection.

We recall the estimate of Seysen~\cite[Theorem~7]{Seysen} in the
form used by Bennett, Dadush and Stephens-Davidowitz
\cite[Theorem~20]{BDS}. Here and below a basis also denotes the
matrix whose columns are its vectors.

\begin{lemma}[Seysen's inequality]\label{lem:assembly}
Let \(\Bcal=O\diag(g_1,\ldots,g_n)U\) be the Gram--Schmidt
factorization of a basis of \(\Lambda\) and let \(Z\in N_n(\Z)\).
Then \(\Bcal Z\) is a basis of \(\Lambda\) with the same
Gram--Schmidt lengths. With \(W=UZ\) we have
\begin{equation}\label{eq:assembly}
 S(\Bcal Z)\le n S'(W)^2\,\eta(\Bcal).
\end{equation}
\end{lemma}
\begin{proof}
Each new column differs from the original one by an integral
combination of preceding columns. This preserves the lattice and the
orthogonal components obtained in Gram--Schmidt. The basis matrix
and the dual basis matrix are respectively
\[
 O\diag(g_1,\ldots,g_n)W,\qquad
 O\diag(g_1^{-1},\ldots,g_n^{-1})(W^{-1})^{\mathsf T}.
\]
In column \(i\) of the first matrix, only indices \(a\le i\) occur
before applying \(O\). In column \(i\) of the second, only indices
\(b\ge i\) occur. Bounding each column norm by \(\sqrt n\) times
its largest absolute coordinate before applying \(O\) gives
\eqref{eq:assembly}, since \(g_a/g_b\le\eta(\Bcal)\) for these indices.
\end{proof}

\subsection{Gaussian mass}
For \(a>0\) the Gaussian mass of \(L\) at radius \(a\), or of a
translate by \(-y\) with \(y\in\Span L\), is
\[
 \theta_a(L-y)=\sum_{x\in L}\exp\bigl(-\pi\|x-y\|^2/a^2\bigr).
\]
The translation inequality~\eqref{eq:translated} is due to
Banaszczyk~\cite{Ban} and appears as Claim~2.2 of Regev and Stephens-Davidowitz~\cite{RSD}.
We derive the moment bound~\eqref{eq:second} below from Poisson
summation.

\begin{lemma}\label{lem:gauss}
Let \(L\) have rank \(h\) and covolume \(D\). For \(a>0\)
and \(y\in\Span L\),
\begin{subequations}
\begin{align}
 \theta_a(L-y)&\le\theta_a(L),\label{eq:translated}\\
 \theta_a(L)&=\frac{a^h}{D}\theta_{1/a}(L^*).\label{eq:dual}
\end{align}
\end{subequations}
The function \(a\mapsto\theta_a(L)/a^h\) is nonincreasing, and
\begin{align}
 \sum_{x\in L}\|x\|^2 e^{-\pi\|x\|^2/a^2}
 &\le \frac{ha^2}{2\pi}\theta_a(L),\label{eq:second}\\
 \theta_{\sqrt2 a}(L)^2&\le\theta_a(L)\theta_{2a}(L).\label{eq:convex}
\end{align}
\end{lemma}
\begin{proof}
Poisson summation gives~\eqref{eq:dual}. For the translate, the
summands on the dual side acquire factors of absolute value one,
which gives~\eqref{eq:translated}. Since the dual mass in~\eqref{eq:dual}
is nonincreasing in \(a\), so is \(\theta_a(L)/a^h\). Its derivative
gives~\eqref{eq:second}. To see~\eqref{eq:convex}, group the product
sum over \(x,y\in L\) by \(u=x+y\) and complete the square. This gives
\[
 \theta_{\sqrt2 a}(L)^2
 =\sum_{u\in L}e^{-\pi\|u\|^2/(4a^2)}\theta_a(L-u/2),
\]
and the claim follows from~\eqref{eq:translated}.
\end{proof}

\begin{lemma}\label{lem:small}
If \(\theta_\sigma(J)\le2\) for a lattice \(J\) of positive rank,
then its least nonzero length satisfies
\(\lambda_1(J)\ge c_0\sigma\), where \(c_0=\sqrt{\log 2/\pi}\).
Moreover,
\begin{equation}\label{eq:small}
 \theta_a(J)\le 1+2^{1-(\sigma/a)^2}\qquad(0<a\le\sigma).
\end{equation}
\end{lemma}
\begin{proof}
Each nonzero \(x\) occurs with \(-x\). The two terms together
have weight at most one since the origin contributes one.
Taking a shortest vector gives \(2e^{-\pi\lambda_1(J)^2/\sigma^2}\le1\), hence the length bound. On decreasing the radius to
\(a\le\sigma\), each nonzero term is multiplied by at most
\(2^{1-(\sigma/a)^2}\), proving~\eqref{eq:small}.
\end{proof}

\subsection{Stable factors}
A lattice is stable if its covolume is one and every nonzero
sublattice has covolume at least one in its span. We use the
canonical filtration of Stuhler~\cite{Stuhler} and Grayson~\cite{Grayson}
in the form of~\cite[Proposition~2.5]{RSD}, together with the
reverse Minkowski theorem~\cite[Theorem~1.2]{RSD}.

\begin{proposition}[Filtration and initial mass bounds]\label{prop:stable}
Every lattice \(\Lambda\) of positive rank has a filtration by
primitive sublattices
\[
 0=\Lambda_0\subsetneq\Lambda_1\subsetneq\cdots
       \subsetneq\Lambda_k=\Lambda,\qquad
 \Lambda_i/\Lambda_{i-1}=\alpha_i F_i,
\]
where \(0<\alpha_1<\cdots<\alpha_k\) and the \(F_i\) are stable.
For each stable lattice \(F\) of rank \(r\ge1\), its dual is stable
and
\[
 \theta_a(F),\ \theta_a(F^*)\le3/2,\qquad a=[10(\log r+2)]^{-1}.
\]
\end{proposition}

We call the \(F_i\) the normalized factors. Since the scales
\(\alpha_i\) increase, rescaling the factors can only decrease a
ratio of a length in an earlier factor to a length in a later one.
This is why we need bounds on lengths and their reciprocals only
within the normalized factors.

\section{Upper unitriangular matrices}\label{sec:shear}

A bound on the entries of \(W=UZ\) alone leaves open the size of
\(W^{-1}\). To keep the two estimates symmetric, we express \(W\) as
a product of two matrices of the form \(I+A\) with \(A^2=0\).
Their inverses then have the same form with a change of sign.
The two matrices act on complementary sets of indices before
conjugation. This parity distinction is what permits the integrality
conditions to be imposed one superdiagonal at a time.

\begin{proof}[Proof of Theorem~\ref{prop:shear}]
For \(n=1\) the identity suffices. We number rows and columns from \(1\).
Let \(P_1,Q_1\) be strictly upper triangular matrices supported on odd
rows and even columns, and \(P_2,Q_2\) strictly upper triangular matrices
supported on even rows and odd columns. Each squares to zero. We use the matrices
\[
 A_1=(I+Q_2)P_1(I-Q_2),\qquad A_2=(I+Q_1)P_2(I-Q_1),\qquad
 W=(I+A_1)(I+A_2).
\]
Conjugation preserves the square-zero property, so
\(W^{-1}=(I-A_2)(I-A_1)\). We choose all permitted entries of the
four parameter matrices in \([0,1)\), except for the first
superdiagonal of \(P_1+P_2\), which will lie in \([1,2)\).

We call \(j-i\) the offset of entry \((i,j)\). Each parameter matrix
uses only odd positive offsets. A product contributes at offset \(d\)
only through offsets summing to \(d\). Expanding to degree two,
\begin{equation}\label{eq:expansion}
 W=I+P_1+P_2+Q_2P_1-P_1Q_2+Q_1P_2-P_2Q_1+P_1P_2+P_{\ge3},
\end{equation}
where every monomial of \(P_{\ge3}\) has at least three factors.
At offset \(d\), the difference between \(U^{-1}W\) and \(W\) is
determined by \(U^{-1}\) and the entries of \(W\) of smaller offset.
We impose integrality of \(U^{-1}W\) in order of increasing offset.

\par\textit{Case 1 (odd offsets).}
At odd \(d\), all nonlinear contributions to~\eqref{eq:expansion}
have at least three factors, each of offset at most \(d-2\). They
have already been fixed. The new entries of \(P_1+P_2\) appear with
coefficient one. Each can therefore be chosen in the prescribed
interval of length one. The entries of \(Q_2+Q_1\) of offset \(d\)
have yet to occur. In particular, write
\[
 \mu_i=(P_1+P_2)_{i,i+1}\in[1,2),\qquad 1\le i<n.
\]

\par\textit{Case 2 (even offsets).}
For even \(d\) the undetermined entries are
\(\xi_i=(Q_2+Q_1)_{i,i+d-1}\), \(1\le i\le n-d+1\).
The terms from \(P_1P_2\) and \(P_{\ge3}\) are fixed. The remaining
quadratic terms give
\begin{equation}\label{eq:offset}
 (U^{-1}W)_{i,i+d}=c_i+\mu_{i+d-1}\xi_i-\mu_i \xi_{i+1},
 \qquad 1\le i\le n-d ,
\end{equation}
with \(c_i\) known. For odd \(i\) the two displayed variable terms
come from \(Q_1P_2\) and \(-P_1Q_2\). For even \(i\) they come from \(Q_2P_1\)
and \(-P_2Q_1\). This also covers \(d=2\). Taking \(\xi_1=0\) and
\[
 \xi_{i+1}=\frac{\{c_i+\mu_{i+d-1}\xi_i\}}{\mu_i},
\]
where braces indicate fractional part, makes~\eqref{eq:offset}
integral. Since \(\mu_i\ge1\), we have \(\xi_{i+1}\in[0,1)\).
These entries leave every earlier offset unchanged.

After offset \(n-1\) all unused entries can be set to zero. Thus
\(Z=U^{-1}W\) belongs to \(N_n(\Z)\). To bound its product with
\(U\) and the inverse of that product, write
\begin{align*}
 W&=(I+Q_2)(I+P_1)(I-Q_2)(I+Q_1)(I+P_2)(I-Q_1),\\
 W^{-1}&=(I+Q_1)(I-P_2)(I-Q_1)(I+Q_2)(I-P_1)(I-Q_2).
\end{align*}
Only two factors in each line have entries of magnitude exceeding one,
and these are bounded by two. A term with \(\ell\) strictly upper steps
uses \(\ell-1\) strictly intermediate indices. For \(i<j\) each entry
in absolute value is therefore at most
\[
 4\sum_{\ell=1}^6\binom6{\ell}\binom{j-i-1}{\ell-1}
 =4\binom{j-i+5}{5}
 \le4\binom{n+4}{5}\le2(n+1)^5.
\]
The last inequality uses \(\binom{n+4}{5}\le(n+4)^5/120\) and \(n+4\le2(n+1)\) for \(n\ge2\).
The diagonal entries equal one.
\end{proof}

\section{Controlling the Gram--Schmidt lengths}\label{sec:geometry}

\subsection{The projection lemma}
Fix \(0<\beta\le1/10\). We will work with both a lattice \(L\) of
rank \(h\) and its dual at a common radius \(\sigma\). Two conditions
will recur. One limits the radius in terms of the rank, and the
other bounds the two Gaussian masses there.
\begin{subequations}\label{eq:mass}
\begin{align}
 0<\sigma&\le\min\{2^{-13},(\log(h+2))^{-1/\beta}\},\label{eq:cap}\\
 \theta_\sigma(L)&\le2,\qquad \theta_\sigma(L^*)\le2.\label{eq:both}
\end{align}
\end{subequations}
The first condition persists as both radius and rank decrease.
Retaining the second condition under projection is the main issue.

\begin{lemma}[Projection]\label{lem:projection}
For each \(0<\beta\le1/10\) there is an integer \(h_0=h_0(\beta)\ge4\)
with the following property. Let \(L\) have rank \(h\ge h_0\) and
covolume \(D\ge1/10\), and suppose \(L,\sigma\) satisfy~\eqref{eq:mass}.
For any \(B\) in the indicated range, define \(s\) and \(\rho \) by
\begin{equation}\label{eq:parameters}
 4\sigma^{-1-\beta}\le B\le 200\sigma^{-1-\beta},
 \qquad s=\sigma e^{-2/h},\qquad \rho =B\sqrt{h/(2\pi)} .
\end{equation}
Then there is a primitive \(v\in L\) with
\[
 \rho /2\le\|v\|\le2\rho ,\qquad
 \theta_s(\pi_v L)<2,\qquad \theta_s((\pi_v L)^*)\le2.
\]
\end{lemma}

\begin{remark}
The last bound follows from \((\pi_vL)^*\subseteq L^*\) and
\(s\le\sigma\). The absence of an upper bound on the covolume is
essential to the way we use the lemma. The first projection can
make the covolume of the dual of the projected lattice large, and
that dual is the input to the second projection.
\end{remark}

We defer the proof of Lemma~\ref{lem:projection} to
Sections~\ref{sec:gaussian}--\ref{sec:central}. In this section we
deduce the bounds of the introduction.

\subsection{Matching the two ends of a basis}
We need the bound on \(\|v\|\) to hold for a range of choices of
\(B\). Once \(v\) has been chosen, its actual length determines the
parameter for the second application of the lemma.

\begin{proposition}[A matched pair]\label{prop:pair}
Let \(L\) have rank \(h\ge h_0+2\) and covolume \(D\in[1/2,2]\),
and assume~\eqref{eq:mass}. For \(B=32\sigma^{-1-\beta}\)
and \(\rho =B\sqrt{h/(2\pi)}\) there are primitive vectors
\(v\in L\) and \(w\in(\pi_v L)^*\) with lengths
\[
 a_v=\|v\|\in[\rho /2,2\rho ],\qquad
 a_w=\|w\|\in[a_v/(2D),2a_v/D].
\]
The lattice \(L''=\pi_v L\cap w^\perp\) has rank \(h-2\),
covolume in \([1/2,2]\), and satisfies~\eqref{eq:mass} at radius
\(s_2=\sigma e^{-2/h-2/(h-1)}\) in that rank.
If \(g_1',\ldots,g_{h-2}'\) are the Gram--Schmidt lengths of a
basis of \(L''\), then \(L\) has a basis with lengths
\begin{equation}\label{eq:list}
 (a_v,g_1',\ldots,g_{h-2}',1/a_w).
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:projection} with the specified \(B\) gives the first
vector \(v\). We write
\[
 a_v=\|v\|,\qquad L'=\pi_v L,\qquad s=\sigma e^{-2/h}.
\]
Both masses for \(L'\) are at most two at radius \(s\).
Extending the primitive vector \(v\) to a basis and computing its
volume gives \(\det L'=D/a_v\). Thus
\[
 \det((L')^*)=a_v/D\ge (B/4)\sqrt{h/(2\pi)}>1/10 .
\]
For the dual step in rank \(h-1\) the appropriate parameter is
\[
 B'=\frac{a_v}{D}\sqrt{\frac{2\pi}{h-1}} .
\]
The interval for \(a_v\) gives
\[
 \frac{B'}{B}\in[1/4,4]\sqrt{\frac h{h-1}}\subset[1/4,5].
\]
Consequently \(B's^{1+\beta}\) lies between
\(8e^{-2(1+\beta)/h}\) and \(160\), hence in \([4,200]\).
The choice of \(B'\) makes the center of the second length interval
exactly \(a_v/D\).

The bounds just established allow us to use Lemma~\ref{lem:projection}
on \((L')^*\) with parameter \(B'\).
The resulting primitive dual vector \(w\) satisfies
\(a_w=\|w\|\in[a_v/(2D),2a_v/D]\). Set
\[
 L''=L'\cap w^\perp,\qquad s_2=se^{-2/(h-1)} .
\]
Biduality gives \((L'')^*=\pi_w((L')^*)\). The second projection
therefore bounds the dual mass of \(L''\), while its primal mass
is bounded by restriction from \(L'\). Primitivity of \(w\) makes
the homomorphism \(x\mapsto\langle w,x\rangle\) from \(L'\) to
\(\Z\) surjective. The layers parallel to its kernel have spacing
\(1/a_w\), so
\begin{equation}\label{eq:pair}
 \det L''=D\,a_w/a_v\in[1/2,2],\qquad
 \theta_{s_2}(L''),\ \theta_{s_2}((L'')^*)\le2 .
\end{equation}
These inequalities restore the hypotheses at rank \(h-2\) without dilating \(L''\).

Every basis of \(L''\) extends to a basis of \(L'\) by adjoining
an element on which \(w\) takes value one. The final orthogonal
component has length \(1/a_w\). Since the projection has kernel
\(\Z v\), lifting this basis to \(L\) and prepending \(v\) gives
a basis with the list~\eqref{eq:list}. The representatives chosen
for the lifts have no effect on these lengths.
\end{proof}

\subsection{The last few lengths}
At bounded rank the shortest-vector bound of Lemma~\ref{lem:small}
suffices to complete the basis. In the following estimate the cost of
each projection is a fixed factor, which is why we use it only at
the end.

\begin{lemma}[Bounded rank]\label{lem:bounded}
Suppose \(1\le h\le h_0+1\) and \(L\) satisfies~\eqref{eq:both}.
There is a basis of \(L\) with Gram--Schmidt lengths in
\[
 \left[c_0(\sqrt3/2)^{h_0}\sigma,\,
       \frac{h_0+1}{c_0\sigma}\right].
\]
\end{lemma}
\begin{proof}
At each step we take a shortest nonzero vector and project orthogonally
to its complement. Since every such vector is primitive, successive
lifts give a basis. For any lattice \(P\) of rank \(j\) arising in the
process, its dual \(P^*\) is a sublattice of \(L^*\). Thus
\(\lambda_1(P^*)\ge c_0\sigma\) by Lemma~\ref{lem:small}.
Minkowski's convex body theorem for cubes in the spans of \(P\) and \(P^*\)
gives
\[
 \lambda_1(P)\le\sqrt j\,(\det P)^{1/j}
        \le \frac{j}{c_0\sigma}.
\]
For the other direction, let \(a,b\) be consecutive shortest lengths.
A vector of length \(b\) has a lift whose component along the
preceding shortest vector has magnitude at most \(a/2\), by reduction
modulo \(a\). Hence \(a^2\le b^2+a^2/4\) by minimality. The first
length is at least \(c_0\sigma\), and there are at most \(h_0\)
transitions, as required.
\end{proof}

\subsection{The cost of iteration}
All normalized factors of a lattice of rank \(n\) can be treated at
one initial radius,
\begin{equation}\label{eq:init}
 \sigma_0=\min\{2^{-13},[10(\log(n+2)+2)]^{-1/\beta}\}.
\end{equation}
For \(1\le r\le n\), we have
\(\sigma_0\le [10(\log r+2)]^{-1}\), so
Proposition~\ref{prop:stable} implies~\eqref{eq:both} for each
normalized factor of rank \(r\). The choice also ensures~\eqref{eq:cap}.

\begin{proposition}\label{prop:iteration}
Every normalized factor of a lattice of rank \(n\) has a basis
whose Gram--Schmidt lengths and their reciprocals are at most
\begin{equation}\label{eq:T}
 T_n=K_\beta n^{5/2+2\beta}\bigl(\log(n+2)\bigr)^{(1+\beta)/\beta}
\end{equation}
for a constant \(K_\beta\) depending only on \(\beta\).
\end{proposition}
\begin{proof}
We start with covolume one. As long as \(h\ge h_0+2\),
Proposition~\ref{prop:pair} determines the two outside lengths.
Equation~\eqref{eq:pair} allows the same argument on the middle
lattice until its rank is at most \(h_0+1\). There we use
Lemma~\ref{lem:bounded}. The successive lists~\eqref{eq:list}
give all the lengths for the factor.

The loss \(e^{-2/j}\) occurs at most once at each rank \(j\)
within any factor. From~\eqref{eq:init} it follows that every radius
used satisfies
\[
 \sigma\ge \sigma_0\exp\left(-2\sum_{j=1}^n\frac1j\right)
 \ge e^{-2}\sigma_0 n^{-2}
 \gg_\beta n^{-2}(\log(n+2))^{-1/\beta}.
\]
In each matched pair both \(a_v\) and \(a_w\) are comparable to
\(\sqrt h\,\sigma^{-1-\beta}\), with absolute comparison constants.
Substituting the lower bound on \(\sigma\) and \(h\le n\) gives
\eqref{eq:T} for the paired lengths and their reciprocals.
The final lengths satisfy the same bound by Lemma~\ref{lem:bounded}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratios}]
For each factor \(\alpha_iF_i\) of Proposition~\ref{prop:stable}
we rescale the basis from Proposition~\ref{prop:iteration} by
\(\alpha_i\). Lifting through the successive projections gives a
basis of \(\Lambda\) since all the kernels are primitive. Its
Gram--Schmidt lengths are the concatenation of the rescaled lists.
A length from factor \(i\) divided by a later length from factor
\(j\ge i\) is bounded by \((\alpha_i/\alpha_j)T_n^2\le T_n^2\).
This gives the claim by~\eqref{eq:T}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given the basis \(\Bcal\) of Theorem~\ref{thm:ratios}, we apply
Theorem~\ref{prop:shear} to its unitriangular factor \(U\).
For the resulting \(Z\), Lemma~\ref{lem:assembly} gives
\[
 S(\Bcal Z)\le4n(n+1)^{10}\eta(\Bcal)
  \ll_\beta n^{16+4\beta}\bigl(\log(n+2)\bigr)^{2+2/\beta}.
\]
This proves~\eqref{eq:beta}. Take
\(\beta=\min\{1/10,\eps/8\}\). Then \(4\beta\le\eps/2\) and the
fixed power of \(\log(n+2)\) is \(O_\eps(n^{\eps/2})\), proving
\eqref{eq:main}.
\end{proof}

\section{Gaussian averages and primitive vectors}\label{sec:gaussian}

\subsection{Strategy}
Throughout Sections~\ref{sec:gaussian}--\ref{sec:central} we work
under the hypotheses of Lemma~\ref{lem:projection}, with the
parameters of~\eqref{eq:parameters}. The estimates must hold uniformly
as \(\sigma\) decreases. For any nonzero vector \(v\in L\), let
\(k(v)=[L\cap\R v:\Z v]\). We seek a vector in the prescribed length
interval for which
\[
 k(v)\theta_s(\pi_v L)<2.
\]
Since the origin contributes one to the Gaussian mass, the inequality
forces \(k(v)=1\) and thus certifies primitivity at the same time as
the mass bound.

We will choose \(v\) at random. The expected value of this product
will be at most \(2-1/(100h)\), whereas the probability of missing
the length interval will be exponentially small in \(h\). The choice
of law is suggested by the following integral identity.

\begin{lemma}[Integration along a vector]\label{lem:period}
For each nonzero \(v\in L\) we have
\begin{equation}\label{eq:wind}
 k(v)\theta_s(\pi_v L)
 =\frac{\|v\|}{s}\int_{-1/2}^{1/2}\theta_s(L-\tau v)\,d\tau.
\end{equation}
\end{lemma}
\begin{proof}
We group the points of \(L\) by their projections.
On the line over any projected point, the longitudinal coordinates
form a coset of \((\|v\|/k(v))\Z\). As \(\tau\) runs through an
interval of length one, the translated longitudinal Gaussian sum
traverses \(k(v)\) full periods. Its integral in \(\tau\) is thus
\(sk(v)/\|v\|\). This proves~\eqref{eq:wind}, including for vectors
that are proper multiples.
\end{proof}

\subsection{The sampling law}
To cancel the factor \(\|v\|\) in Lemma~\ref{lem:period}, we weight each
nonzero vector by a Gaussian divided by its length. Write
\(Z_B=\theta_B(L)\). Equation~\eqref{eq:dual} applied to \(L^*\)
and the dual mass bound give \(D\le2\sigma^{-h}\), so
\[
 Z_B\ge B^h/D\ge (B\sigma)^h/2.
\]
We use the probability law on \(L\setminus\{0\}\) with weights
\[
 \Prob(v)=\frac{1}{N_B}\frac{e^{-\pi\|v\|^2/B^2}}{\|v\|},
 \qquad N_B=\sum_{v\in L\setminus\{0\}}\frac{e^{-\pi\|v\|^2/B^2}}{\|v\|}.
\]
To estimate the normalizing constant \(N_B\), we first consider the
ordinary Gaussian conditioned on \(v\ne0\). Its second moment is
at most \(\rho ^2 Z_B/(Z_B-1)\) by~\eqref{eq:second}.
Jensen's inequality for \(x\mapsto x^{-1/2}\) gives
\begin{equation}\label{eq:normalizer}
 N_B\ge \frac{Z_B}{\rho }(1-1/Z_B)^{3/2}.
\end{equation}
Since \(B\sigma\ge4\), the correction \((1-1/Z_B)^{3/2}\) is
\(1+O(e^{-ch})\).

\begin{lemma}\label{lem:shell}
For all sufficiently large \(h\) at fixed \(\beta\),
\[
 \Prob\{\|v\|\notin[\rho /2,2\rho ]\}=O(e^{-ch}).
\]
\end{lemma}
\begin{proof}
For \(\|v\|>2\rho \) the unweighted mass is at most
\(e^{-h}\theta_{\sqrt2B}(L)\le e^{-h}2^{h/2}Z_B\).
In this range the reciprocal length is at most \(1/(2\rho )\), so
division by the lower bound~\eqref{eq:normalizer} gives the required decay.

For the lower tail we partition the vectors into shells
\(\rho /2^{j+1}<\|v\|\le \rho /2^j\), \(j\ge1\). For each \(j\) with
\(B/2^j\ge1/\sigma\), the number of lattice points in the entire
ball \(\|v\|\le \rho /2^j\) is at most
\[
 e^{h/2}\theta_{B/2^j}(L)
 \le2e^{h/2}2^{-jh}Z_B
\]
by~\eqref{eq:dual} and~\eqref{eq:both}. The reciprocal length is
at most \(2^{j+1}/\rho \). Summing the resulting bounds and dividing
by \(N_B\) gives
\(O(e^{h/2}\sum_{j\ge1}2^{-j(h-1)})\), exponentially small.

The remaining vectors have norm at most
\(\sqrt{h/(2\pi)}/\sigma\). Their count is bounded by
\(e^{h/2}\theta_{1/\sigma}(L)\), and every reciprocal length by
\(1/(c_0\sigma)\). By~\eqref{eq:dual} and~\eqref{eq:normalizer} their
total probability is at most
\[
 O\left(\frac \rho \sigma e^{h/2}(B\sigma)^{-h}\right)
 \le O\left(\sqrt h\,(e^{1/2}/4)^h\sigma^{\beta h-2-\beta}\right).
\]
The exponent of \(\sigma\) is nonnegative for sufficiently large
\(h\) at fixed \(\beta\).
\end{proof}

\subsection{An integral estimate for the mean}
Our task is now to bound the mean of the left side of~\eqref{eq:wind}.
For \(-1/2\le\tau\le1/2\) let
\[
 E(\tau)=\sum_{v,x\in L}\exp\left[-\pi\left(
       \frac{\|v\|^2}{B^2}+\frac{\|x-\tau v\|^2}{s^2}\right)\right].
\]
Multiplying~\eqref{eq:wind} by the sampling weights cancels
\(\|v\|\). All terms are nonnegative, so we may include \(v=0\)
in the double sum to get an upper bound. With~\eqref{eq:normalizer},
\begin{equation}\label{eq:average}
 \E\bigl[k(v)\theta_s(\pi_v L)\bigr]
 \le(1+O(e^{-ch}))\sqrt{\frac{h}{2\pi}}\,
        \frac Bs\int_{-1/2}^{1/2}\frac{E(\tau)}{Z_B}\,d\tau .
\end{equation}
For a measurable subset \(J\subseteq[-1/2,1/2]\), write
\begin{equation}\label{eq:integral}
 \mathcal I(J)=\sqrt{\frac{h}{2\pi}}\,
        \frac Bs\int_J\frac{E(\tau)}{Z_B}\,d\tau.
\end{equation}
The main term comes from \(J_0=[-s/B,s/B]\).
We write \(J_1=[-1/2,1/2]\setminus J_0\). The following estimate
allows a different choice of coordinates in the two ranges.

\begin{lemma}\label{lem:binary}
For any relatively prime integers \(a,b\), set
\(X=(a^2+(B/s)^2(b-\tau a)^2)^{1/2}\). Then
\begin{equation}\label{eq:binary}
 \frac{E(\tau)}{Z_B}
 \le\frac{\theta_{B/X}(L)}{Z_B}\theta_{sX}(L)
 \le X^{-h}\theta_{X/B}(L^*)\theta_{sX}(L).
\end{equation}
\end{lemma}
\begin{proof}
We may take \((a,b)\) as the first column of a unimodular matrix
with second column \((a',b')\). The substitution
\((v,x)=(ay+a'z,by+b'z)\) is a bijection of \(L^2\). Completing
the square, the quadratic form in the exponent becomes
\[
 \frac{X^2}{B^2}\|y+\lambda z\|^2+\frac{1}{s^2X^2}\|z\|^2
\]
for some real \(\lambda\), since the determinant in the two
variables is \(1/(B^2s^2)\). Summing first over \(y\) gives the
first inequality by~\eqref{eq:translated}. The second follows
from~\eqref{eq:dual} and \(Z_B\ge B^h/D\).
\end{proof}

\section{The integral away from zero}\label{sec:outer}

The two masses on the right of~\eqref{eq:binary} generally occur
at different radii. For some \(\tau\) both radii can exceed
\(\sigma\). We keep the covolume in the estimates for each mass so
that its effect cancels when the estimates are multiplied.

\begin{proposition}[Outer integral]\label{prop:outer}
With the notation of~\eqref{eq:integral}, for all sufficiently large
\(h\) at fixed \(\beta\),
\[
 \mathcal I(J_1)=O_\beta(e^{-c_\beta h}).
\]
\end{proposition}

\subsection{Interpolation on a geometric grid}
We first record the mass estimates that will be used in both regions.
Let
\[
 \ell_0=\log_2(1/\sigma),\qquad M=\lceil4\ell_0\rceil,\qquad
 R=2^{M/2}\sigma\ge1/\sigma .
\]
The exponents in these estimates depend on \(D\) in opposite ways.
Define
\[
 p=h(1-2\ell_0/M)-(2/M)\log_2D,\qquad
 q=h(1-2\ell_0/M)+(2/M)\log_2D,
\]
and write \(p_+=\max(p,0)\).

\begin{lemma}\label{lem:grid}
For all sufficiently large \(h\), the exponents satisfy
\begin{equation}\label{eq:exps}
 p\ge-2/M,\qquad
 q\ge h/2-2\log_2(10)/M\ge0.49h,\qquad
 p_++q-h\le(h+2)/M
\end{equation}
and, for \(1\le Y\le\sigma^{-2}\),
\begin{equation}\label{eq:rounded}
 \theta_{\sigma Y}(L)\le C^hY^{p_+},\qquad
 \theta_{\sigma Y}(L^*)\le C^hY^q .
\end{equation}
At the grid points we also have the sharper estimate
\begin{equation}\label{eq:grid}
 \theta_{\sigma Y}(L)\le20Y^{0.51h}\qquad
 (Y=2^{j/2},\ 0\le j\le M).
\end{equation}
\end{lemma}
\begin{proof}
The exponent bounds follow from \(1/10\le D\le2\sigma^{-h}\)
and \(0\le M-4\ell_0<1\).
By the convexity bound~\eqref{eq:convex} of Lemma~\ref{lem:gauss}, the sequence
\(\log\theta_{2^{j/2}\sigma}(J)\) is convex for \(0\le j\le M\)
for both \(J=L\) and \(J=L^*\).
The initial masses are at most two. At the final radius,
\eqref{eq:dual} gives the bounds \(2R^h/D\) and \(2R^h D\)
respectively. Interpolating between these endpoints, we find that
at every grid point \(Y=2^{j/2}\),
\begin{equation}\label{eq:gridpq}
 \theta_{\sigma Y}(L)\le2Y^p,\qquad
 \theta_{\sigma Y}(L^*)\le2Y^q.
\end{equation}
The exponents \(p_+\) and \(q\) are both \(O(h)\).
Since the grid spacing is a factor \(\sqrt2\), applying
\eqref{eq:gridpq} at the next grid point gives~\eqref{eq:rounded}.
This rounding loses a factor \(C^h\), which would be too costly
for small \(Y\). To prove~\eqref{eq:grid} we instead interpolate
directly at the grid points using the primal endpoint bound \(20R^h\).
This gives exponent \(h(1-2\ell_0/M)\le h(1/2+1/(2M))\), and
\(M\ge52\).
\end{proof}

\subsection{Two ranges for the shortest pair}
The distinction is whether the radius \(X/B\) in~\eqref{eq:binary}
is small enough to use the original dual mass bound directly.

\begin{proof}[Proof of Proposition~\ref{prop:outer}]
For \(\tau\in J_1\) let \(X\) be the minimum of the expression in
Lemma~\ref{lem:binary} over nonzero integer pairs. A minimizing
pair is primitive. We have
\begin{equation}\label{eq:X}
 \sqrt2\le X\le \sqrt{2B/s}\le\sigma^{-2}.
\end{equation}
For the lower bound, \(a=0\) gives \(X\ge B/s\), while
\(|a|\ge2\) gives \(X\ge2\). For \(|a|=1\) we have
\(|b-\tau a|\ge|\tau|>s/B\). For the upper bound apply Minkowski's
theorem to a square for the planar lattice
\(\{(a,(B/s)(b-\tau a)):a,b\in\Z\}\), of covolume \(B/s\).
The last inequality follows from
\(2B/s\le400e^{2/h}\sigma^{-2-\beta}\), \(\beta\le1/10\)
and \(\sigma\le2^{-13}\) for large \(h\).

\par\textit{Case 1. \(X\le B\sigma\).}
Here \(\theta_{X/B}(L^*)\le2\). We cover the range by
\([\sqrt2,2]\) and the intervals \([2^j,2^{j+1}]\) for \(j\ge1\).
Let \([T,Y]\) be any one of these intervals meeting the range.
Then \(Y\le2T\), \(Y\le2B\sigma\) and \(Ys/B\le2\sigma^2<1\).
In particular \(a=0\) is impossible for a pair of length at most \(Y\).
Taking the sign so that \(1\le a\le Y\), such a pair must have
\[
 |b-\tau a|\le Ys/B .
\]
Since \(|\tau|\le1/2\), there are \(O(a)\) possible integers \(b\)
for each \(a\), and the corresponding intervals of \(\tau\) have
length at most \(2Ys/(aB)\). Summing over \(a\) bounds the measure
of \(\{\tau\in J_1:X\le Y\}\) by \(O(Y^2s/B)\).

On the interval \(T\le X\le Y\), monotonicity of the normalized
Gaussian mass and~\eqref{eq:grid} give
\[
 X^{-h}\theta_{sX}(L)
 \le T^{-h}\theta_{\sigma T}(L)
 \le20 T^{-0.49h},
\]
since \(T\) is a grid point with \(T\le\sigma^{-2}\). The measure
estimate cancels the factor \(B/s\) in~\eqref{eq:integral}.
By~\eqref{eq:binary} the total contribution of this range is at most
a constant times
\[
 \sqrt h\left((\sqrt2)^{2-0.49h}
       +\sum_{j\ge1}2^{j(2-0.49h)}\right)=O(e^{-ch}).
\]

\par\textit{Case 2. \(X>B\sigma\).}
Both \(X\) and \(X/(B\sigma)\) belong to \([1,\sigma^{-2}]\)
by~\eqref{eq:X} and \(B\sigma\ge4\).
Applying~\eqref{eq:rounded} of Lemma~\ref{lem:grid} to~\eqref{eq:binary},
with \(s\le\sigma\), gives
\[
 \frac{E(\tau)}{Z_B}
 \le C^{2h}X^{p_++q-h}(B\sigma)^{-q}
 \le C_1^h\sigma^{0.49\beta h}.
\]
Indeed \(\log_2 X\le M/2\), so~\eqref{eq:exps} bounds the power of
\(X\) by \(2^{(h+2)/2}\). Also \(B\sigma\ge4\sigma^{-\beta}\).
Using interval length at most one, the contribution
to~\eqref{eq:integral} is
\[
 O\left(C_1^h\sqrt h\,\sigma^{0.49\beta h-2-\beta}\right)
 =O_\beta(e^{-c_\beta h}).
\]
To see uniformity, the exponent of \(\sigma\) is at least
\(0.24\beta h\) for large \(h\) at fixed \(\beta\), and
\(\sigma^\beta\le1/\log(h+2)\). Combining the two cases gives
the stated estimate for \(\mathcal I(J_1)\).
\end{proof}

\section{The central integral}\label{sec:central}

Here the size of the first correction in \(1/h\) matters. The
normalization of the central integral produces a small positive error.
The decrease from radius \(\sigma\) to \(s\) must give a larger
saving on the nonzero terms of the Gaussian sum.

\begin{proposition}[Central integral]\label{prop:central}
For sufficiently large \(h\) under the hypotheses of
Lemma~\ref{lem:projection}, the integral over \(J_0=[-s/B,s/B]\)
satisfies
\[
 \mathcal I(J_0)
 \le (1+O(h^{-2}))\sqrt{h/(h-2)}(1+2^{-2.95/h}).
\]
\end{proposition}

\begin{proof}
For \(|\tau|\le s/B\), take \((a,b)=(1,0)\) in
Lemma~\ref{lem:binary} and set
\(u=B\tau/s\), \(y=1+u^2=X^2\). By~\eqref{eq:small},
\begin{equation}\label{eq:dualcenter}
 1\le\theta_{X/B}(L^*)\le1+2^{1-(B\sigma/X)^2}
 \le1+2^{1-8\sigma^{-2\beta}}=1+O(h^{-2}),
\end{equation}
since \(\sigma^{-2\beta}\ge\log^2(h+2)\). Substituting
\eqref{eq:dualcenter} into~\eqref{eq:binary} and changing variables
in~\eqref{eq:integral} bounds \(\mathcal I(J_0)\), up to a
multiplicative \(1+O(h^{-2})\), by
\begin{equation}\label{eq:central}
 \sqrt{\frac{h}{2\pi}}\int_{-1}^1 y^{-h/2}
 \sum_{z\in L} e^{-A \ell_z/y}\,du,\qquad
 \ell_z=\pi\|z\|^2/\sigma^2,\quad A=e^{4/h}.
\end{equation}
We separate the terms according to the size of \(\ell_z\).
The numerical constants below give room to compare the two corrections
of order \(1/h\).

\par\textit{Large exponents.}
We compare the terms with \(\ell_z>0.4h\) to those of
\(\sum_z e^{-\ell_z/2}=\theta_{\sqrt2\sigma}(L)\).
Since \(1\le y\le2\) and \(A\ge1\), we have
\[
 e^{-A \ell_z/y}\le e^{-\ell_z/2}\exp\bigl(-0.4h(1/y-1/2)\bigr).
\]
The bound at the first positive grid point in~\eqref{eq:grid}
therefore bounds the contribution of these terms to the integrand by
\[
 20\exp\left(h\left[-\tfrac12\log y-0.4/y+0.2+0.255\log2\right]\right).
\]
The bracket decreases on \([1,2]\) and is less than \(-0.02\)
at one. After integration and multiplication by the prefactor, the
resulting error remains exponentially small.

\par\textit{Small exponents.}
For \(\ell=\ell_z\le0.4h\), we extend the integral in~\eqref{eq:central}
to the real line term by term. The normalization is
\begin{equation}\label{eq:gamma}
 \sqrt{\frac h{2\pi}}\int_{\R}(1+u^2)^{-h/2}\,du
 =\sqrt{h/2}\,\frac{\Gamma((h-1)/2)}{\Gamma(h/2)}
 \le\sqrt{\frac h{h-2}},
\end{equation}
where the last step uses log-convexity of the gamma function.
Under the probability density proportional to \((1+u^2)^{-h/2}\),
the variable \(V=u^2/(1+u^2)\) has the beta distribution with
parameters \(1/2,(h-1)/2\). In particular
\(\E V^j=(1/2)_j/(h/2)_j\), with rising factorials. Expanding
the exponential and using \((h/2)_j\ge(h/2)^j\) gives
\[
 \E e^{A\ell V}\le(1-2A\ell /h)^{-1/2}.
\]
Indeed \(1+4/h\le A\le1.001\) for large \(h\), so \(2A\ell /h<1\).
As \(1/y=1-V\), putting \(x=\ell/h\) yields
\begin{align*}
 \frac{\E e^{-A\ell /y}}{e^{-\ell}}
 &\le \exp\bigl(-(A-1)\ell-\tfrac12\log(1-2Ax)\bigr)
 \le \exp(\phi(x)),\\
 \phi(x)&=-4x-\tfrac12\log(1-2.002x).
\end{align*}
For \(0\le x\le0.02\),
\begin{equation}\label{eq:derivative}
 \phi'(x)\le-4+1.001/0.95996<-2.95.
\end{equation}
On \([0.02,0.4]\), convexity bounds \(\phi\) above by its larger
endpoint value, at most \(-0.059\), using~\eqref{eq:derivative}
and \(\phi(0.4)<-0.79\).
For \(z\ne0\) we have \(\ell_z\ge\log2\). Thus both intervals give
an upper bound \(2^{-2.95/h}\) for the ratio when \(h\) is
sufficiently large. The zero vector contributes ratio one. The total
of the original weights \(e^{-\ell_z}\) over all nonzero vectors is at
most one by~\eqref{eq:both}. Summing the contributions, restoring
the normalization~\eqref{eq:gamma} and absorbing the exponentially
small error proves the proposition.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:projection}]
By~\eqref{eq:average}, the expectation is bounded by the sum of
the two integrals in Propositions~\ref{prop:outer}
and~\ref{prop:central}, up to the factor \(1+O(e^{-ch})\).
Consequently,
\begin{align*}
 \E\bigl[k(v)\theta_s(\pi_v L)\bigr]
 &\le (1+O(h^{-2}))\sqrt{h/(h-2)}(1+2^{-2.95/h})
            +O_\beta(e^{-c_\beta h})\\
 &= 2-\frac{2.95\log2-2}{h}+O_\beta(h^{-2})\\
 &\le 2-\frac{1}{100h}
\end{align*}
for sufficiently large \(h\), since \(2.95\log2-2>0.04\).
The random variable on the left is at least one, so the probability
that it is strictly below two is at least \(1/(100h)\).
By Lemma~\ref{lem:shell}, the probability of missing the desired
length interval is smaller. We obtain a vector in the interval with
\(k(v)=1\) and \(\theta_s(\pi_v L)<2\), as required.
\end{proof}

\section*{Declarations}
\declaration{Formal verification and availability}
The Lean proofs of~\eqref{eq:main} and~\eqref{eq:beta} are archived
in~\cite{Kiwi} under the names \texttt{sharp\_polynomial\_seysen} and
\texttt{sharp\_polylog\_seysen}, respectively. They treat full lattices
in finite-dimensional real inner product spaces and use Lean~4.35.0
with Mathlib revision \texttt{56a005855e}.
The written and formal proofs use the same Gaussian estimate in
Proposition~\ref{prop:stable}. Here we cite Regev and
Stephens-Davidowitz~\cite{RSD}. Lean deduces it from the reverse
Minkowski bound of Letwin, Reis and Rothvoss~\cite[\S\,4.4]{LRR}
in Anthropic's formalization~\cite{Anthropic} (Apache~2.0).
That formalization bounds the mass by \(3/2\) at radius \(1/t\)
when \(t^2\ge130\log(r+1)\) for a stable lattice of rank \(r\).
Both Lean theorems use only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}.

To accommodate Hexagon's file-count limit, the Lean sources are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Kiwi}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2 and Claude Opus 5.6
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the two bounds \eqref{eq:main} and~\eqref{eq:beta} in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par


\begin{references}
\bibitem{Ajtai}
M.~Ajtai, Optimal lower bounds for the Korkine--Zolotareff parameters
of a lattice and for Schnorr's algorithm for the shortest vector problem,
\emph{Theory Comput.} \textbf{4} (2008), 21--51.
\doiref{10.4086/toc.2008.v004a002}.

\bibitem{Anthropic}
Anthropic, PBC,
\emph{formal-math}, Lean~4 source, 2026,
\url{https://github.com/anthropics/formal-math},
\href{https://github.com/anthropics/formal-math/blob/6bb031d7ecd6f25331359cd20e5d4333f389da9b/lattices/proof/QL/Lattice/ReverseMinkowski/Bound.lean}{\nolinkurl{lattices/proof/QL/Lattice/ReverseMinkowski/Bound.lean}},
revision \texttt{6bb031d7ec}.

\bibitem{Ban}
W.~Banaszczyk, New bounds in some transference theorems in the
geometry of numbers,
\emph{Math. Ann.} \textbf{296} (1993), 625--635.
\doiref{10.1007/BF01445125}.

\bibitem{Bennett}
H.~Bennett, \href{https://home.cs.colorado.edu/~hbennett/publications/bases.pdf}{A block enumeration technique for lattice basis reduction},
manuscript, 2 November 2018.

\bibitem{BDS}
H.~Bennett, D.~Dadush and N.~Stephens-Davidowitz,
On the lattice distortion problem,
\emph{24th Annual European Symposium on Algorithms (ESA 2016)},
LIPIcs \textbf{57} (2016), 9:1--9:17.
\doiref{10.4230/LIPIcs.ESA.2016.9}.
Full version \arxivref{1605.03613v3}.

\bibitem{BH}
S.~L. Berg and M.~Henk,
Discrete analogues of John's theorem,
\emph{Moscow J. Comb. Number Theory} \textbf{8} (2019), no.~4, 367--378.
\doiref{10.2140/moscow.2019.8.367}.
Preprint \emph{On a discrete John-type theorem}, \arxivref{1904.05280v1}.

\bibitem{DR}
D.~Dadush and O.~Regev, Towards strong reverse Minkowski-type
inequalities for lattices, \emph{57th Annual IEEE Symposium on Foundations
of Computer Science (FOCS 2016)}, 447--456.
\doiref{10.1109/FOCS.2016.55}.

\bibitem{DRS}
D.~Dadush, O.~Regev and N.~Stephens-Davidowitz, On the closest
vector problem with a distance guarantee,
\emph{29th Conference on Computational Complexity (CCC 2014)}, 98--109.
\doiref{10.1109/CCC.2014.18}. \arxivref{1409.8063v2}.

\bibitem{EKF}
T.~Espitau, P.~Kirchner and P.-A.~Fouque, Algebraic and Euclidean
lattices: optimal lattice reduction and beyond, preprint (2019),
\arxivref{1912.04586v1}.

\bibitem{Grayson}
D.~R. Grayson, Reduction theory using semistability,
\emph{Comment. Math. Helv.} \textbf{59} (1984), 600--634.
\doiref{10.1007/BF02566369}.

\bibitem{HL}
J.~H\aa stad and J.~C. Lagarias,
Simultaneously good bases of a lattice and its reciprocal lattice,
\emph{Math. Ann.} \textbf{287} (1990), 163--174. \doiref{10.1007/BF01446883}.

\bibitem{HRS}
C.~Hunkenschr\"oder, G.~Reuland and M.~Schymura,
On compact representations of Voronoi cells of lattices,
\emph{Math. Program.} \textbf{183} (2020), 337--358.
\doiref{10.1007/s10107-019-01463-3}.

\bibitem{LLS}
J.~C. Lagarias, H.~W. Lenstra, Jr., and C.-P. Schnorr,
Korkin--Zolotarev bases and successive minima of a lattice and its
reciprocal lattice,
\emph{Combinatorica} \textbf{10} (1990), no.~4, 333--348.
\doiref{10.1007/BF02128669}.

\bibitem{LRR}
B.~Letwin, V.~Reis and T.~Rothvoss,
Strongly log-concave measures and lattices,
preprint (2026), \arxivref{2610.29238v2}.

\bibitem{Li}
J.~Li, On the smallest ratio problem of lattice bases,
\emph{International Symposium on Symbolic and Algebraic Computation
(ISSAC 2021)}, 289--296. \doiref{10.1145/3452143.3465517}.

\bibitem{Maze}
G.~Maze,
Some inequalities related to the Seysen measure of a lattice,
\emph{Linear Algebra Appl.} \textbf{433} (2010), no.~8--10, 1659--1665.
\doiref{10.1016/j.laa.2010.06.017}. \arxivref{0911.5049v3}.

\bibitem{RSD}
O.~Regev and N.~Stephens-Davidowitz,
A reverse Minkowski theorem,
\emph{Ann. of Math. (2)} \textbf{199} (2024), no.~1, 1--49.
\doiref{10.4007/annals.2024.199.1.1}. \arxivref{1611.05979v6}.

\bibitem{Seysen}
M.~Seysen,
Simultaneous reduction of a lattice basis and its reciprocal basis,
\emph{Combinatorica} \textbf{13} (1993), no.~3, 363--376.
\doiref{10.1007/BF01202355}.

\bibitem{SeysenMeasure}
M.~Seysen, A measure for the non-orthogonality of a lattice basis,
\emph{Combin. Probab. Comput.} \textbf{8} (1999), no.~3, 281--291.
\doiref{10.1017/S0963548399003764}.

\bibitem{Stuhler}
U.~Stuhler, Eine Bemerkung zur Reduktionstheorie quadratischer Formen,
\emph{Arch. Math.} \textbf{27} (1976), 604--610.
\doiref{10.1007/BF01224726}.

\bibitem{Kiwi}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, Zenodo, 2026. \doiref{10.5281/zenodo.25792506}.
Lean source \path{formalization/KiwiLean/R189/SeysenFromLRR.lean}.

\end{references}
\end{document}